\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Low-degree testing on the symmetric group: the derivative test is sound with the optimal power of n in every degree, in characteristic 0 or greater than n},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathbb{F}}
\newcommand{\rej}{\mathrm{rej}}
\newcommand{\dist}{\mathrm{dist}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\pos}{\mathrm{pos}}
\newcommand{\val}{\mathrm{val}}
\newcommand{\anch}{\mathrm{anc}}
\newcommand{\del}{\mathrm{del}}
\newcommand{\Sym}{\mathrm{Sym}}

\newcommand{\Pot}{\mathrm{Pot}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\Fo}{\mathfrak{F}}

\title{Low-degree testing on the symmetric group: the derivative test is sound with the optimal power of $n$ in every degree, in characteristic $0$ or greater than $n$}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A function on the symmetric group $S_n$ has degree at most $d$ if it is a sum of functions each depending on the images of at most $d$ points. The derivative test draws a uniform permutation $\sigma$ and $d+1$ pairwise disjoint transpositions, and rejects $f$ when the alternating sum of $f$ over the $2^{d+1}$ products of $\sigma$ with subsets of the transpositions is nonzero. We prove: for every $d$ there is $c_d>0$ such that, for every $n\ge 2d+2$ and every field of characteristic $0$ or greater than $n$, the test rejects $f$ with probability at least $c_d\,n^{-(d+1)}$ times the normalized Hamming distance from $f$ to the functions of degree at most $d$. For this test the exponent $d+1$ cannot be lowered. In degree one the bound holds for functions into every abelian group without elements of order two.
\end{abstract}

\section{Introduction}

Low-degree tests ask whether a function that passes a local check with high probability must be close, in Hamming distance, to a polynomial of low degree. Testing closeness to low degree with few queries to the function is a basic problem of theoretical computer science, studied over many domains and ranges \cite[Section~1]{ABSSW}; the quantity of interest is how the rejection probability of the check grows with the distance. On the cube $\F_2^n$ the classical check is that all $(d+1)$-fold derivatives vanish; see~\cite{ABSSW} and the references given there. This note treats the symmetric group $S_n$, where the functions of degree at most $d$ are the span of the indicators of the sets $\{\sigma:\sigma(i_1)=x_1,\dots,\sigma(i_d)=x_d\}$; over the reals this span is the sum of the isotypic components of the partitions with first part at least $n-d$ \cite[Theorem~7]{EFP}. For Boolean functions on $S_n$, Filmus showed that a function close in $L_2$ to degree one differs on a small set from a maximum of indicators of sets $\{\sigma:\sigma(i)=x\}$ \cite[Theorem~1.1]{Fil21}. For functions from the Boolean slice to an abelian group, Amireddy, Behera, Srinivasan, Sudan and Willumsgaard~\cite{ABSSW} gave a low-degree test with $O_d(1)$ queries whose rejection probability is proportional to the distance. We analyze the direct analog on $S_n$ of the derivative test, in which the directions are disjoint transpositions.

\paragraph{The test.} Let $n\ge2$ and $[n]=\{1,\dots,n\}$; elements of the domain of a permutation are \emph{positions}, elements of its range are \emph{values}, and a pair $(i,x)$ of a position and a value is a \emph{cell}. For $\sigma\in S_n$ and a transposition $\tau=(a\ b)$ of positions, $\sigma\tau$ is $\sigma$ with the values at $a$ and $b$ exchanged. Let $A$ be an abelian group. For $f:S_n\to A$ put $\partial_\tau f(\sigma)=f(\sigma)-f(\sigma\tau)$; for pairwise disjoint $\tau_1,\dots,\tau_k$ the operators $\partial_{\tau_j}$ commute and
\[
\partial_{\tau_1}\cdots\partial_{\tau_k}f(\sigma)=\sum_{J\subseteq[k]}(-1)^{|J|}f\Bigl(\sigma\prod_{j\in J}\tau_j\Bigr).
\]
For $d\ge0$ and $n\ge2d+2$ the \emph{derivative test of degree $d$} draws $\sigma\in S_n$ uniformly and, independently, a uniform ordered tuple $(\tau_1,\dots,\tau_{d+1})$ of pairwise disjoint transpositions, and rejects when $\partial_{\tau_1}\cdots\partial_{\tau_{d+1}}f(\sigma)\ne0$. Its rejection probability is $\rej_d(f)$.

\paragraph{Degree.} Let $\cD_d$ be the set of $d$-sets of cells with $d$ distinct positions and $d$ distinct values. A \emph{$d$-potential} is a function $Q:\cD_d\to A$, and
\[
p_Q(\sigma)=\sum_{D\in\cD_d,\ D\subseteq\Gamma(\sigma)}Q(D),\qquad \Gamma(\sigma)=\{(i,\sigma(i)):i\in[n]\},\qquad V_d(A)=\{p_Q:\ Q\text{ a $d$-potential}\}.
\]
So $V_0(A)$ is the set of constants and $V_1(A)=\{\sigma\mapsto\sum_iB(i,\sigma(i))\}$. For $1\le d\le n$ we have $V_{d-1}(A)\subseteq V_d(A)$, because for $D'\in\cD_{d-1}$ and a position $i$ not used by $D'$ the indicator of $D'\subseteq\Gamma(\sigma)$ is the sum over the values $x$ not used by $D'$ of the indicators of $D'\cup\{(i,x)\}\subseteq\Gamma(\sigma)$. Over a field, $V_d$ is the span of the indicators described above. The distance $\dist(f,V)$ is the least fraction of $\sigma\in S_n$ at which $f$ differs from a member of $V$. Throughout, a statement in square brackets stands for $1$ if it holds and $0$ otherwise.

\begin{theorem}\label{thm:main}
For every integer $d\ge0$ there is a constant $c_d>0$ such that for every $n\ge2d+2$, every field $\F$ of characteristic $0$ or of characteristic greater than $n$, and every $f:S_n\to\F$,
\[
\rej_d(f)\ \ge\ c_d\,n^{-(d+1)}\,\dist\bigl(f,V_d(\F)\bigr).
\]
In particular, for these $n$ and $\F$, the test accepts $f$ with probability $1$ if and only if $f\in V_d(\F)$.
\end{theorem}

\paragraph{Scope.} The statement is for every $d\ge0$, every $n\ge2d+2$ (the least $n$ with $d+1$ disjoint transpositions), fields of characteristic $0$ or $p>n$, and normalized Hamming distance. It is a lower bound on the rejection probability with a factor $n^{-(d+1)}$; by Proposition~\ref{prop:opt} this factor cannot be replaced by $n^{-s}$ with $s<d+1$ for this test, so the theorem does not give a tester whose rejection probability is proportional to the distance with a constant independent of $n$. The constants $c_d$ of the proof are explicit (given by $c_0=2$, $c_1=4/49$, the recursion of Theorem~\ref{thm:large} and the minimum in the proof of Theorem~\ref{thm:main}); we do not optimize them, and the best constant is not determined here beyond the upper bound $(d+1)!\,4^{d+1}$ of Proposition~\ref{prop:opt}. For $d=1$ every characteristic other than $2$ is allowed (Theorem~\ref{thm:one}). For $d\ge2$ and $n\ge n_d=d\,2^d+2d+1$ the characteristic need only exceed $3d$ (Theorem~\ref{thm:large}); for $d\ge2$, an odd characteristic $p\le n$ and either $n<n_d$ or $p\le3d$, nothing is proved here. In characteristic $2$ the statement is false for every $d\ge1$ (Proposition~\ref{prop:char2}).

\begin{theorem}\label{thm:large}
Let $d\ge2$ and $n_d=d\,2^d+2d+1$. For every $n\ge n_d$, every field $\F$ of characteristic $0$ or of characteristic greater than $3d$, and every $f:S_n\to\F$,
\[
\rej_d(f)\ \ge\ c'_d\,n^{-(d+1)}\,\dist\bigl(f,V_d(\F)\bigr),\qquad c'_1=\tfrac4{49},\quad c'_d=\frac{2\,c'_{d-1}}{1+\overline K_d(n_d)}\ \ (d\ge2),
\]
where $\overline K_d(n)$ is the explicit quantity defined in Theorem~\ref{thm:ltg} (Section~\ref{sec:ltg}).
\end{theorem}

\begin{theorem}\label{thm:one}
Let $G$ be an abelian group with no element of order $2$. For every $n\ge4$ and every $f:S_n\to G$,
\[
\rej_1(f)\ \ge\ \frac{4}{49\,(n-1)(n-3)}\ \dist\bigl(f,V_1(G)\bigr).
\]
In particular $\rej_1(f)=0$ if and only if $f(\sigma)=\sum_iB(i,\sigma(i))$ for some $B:[n]\times[n]\to G$.
\end{theorem}

\begin{proposition}\label{prop:zero}
For every $n\ge2$, every set $\Sigma$ and every $f:S_n\to\Sigma$, with $\sigma$ uniform in $S_n$ and $\tau$ a uniform transposition,
\[
\Pr[f(\sigma)\ne f(\sigma\tau)]\ \ge\ \frac{2}{n-1}\,\min_{s\in\Sigma}\Pr[f(\sigma)\ne s].
\]
Equality holds when $n$ is even and $f$ is the indicator of $\sigma(1)\in B$ for a set $B$ of $n/2$ values.
\end{proposition}

\begin{proposition}\label{prop:opt}
Let $A$ be an abelian group, $g_0\in A$ nonzero, $d\ge0$, $n\ge2d+2$, and let $f(\sigma)=g_0$ if $\sigma(l)\le\lfloor n/2\rfloor$ for every $l\in\{1,\dots,d+1\}$ and $f(\sigma)=0$ otherwise. Then $f\notin V_d(A)$ and
\[
\rej_d(f)\ \le\ \frac{4^{d+1}}{\binom{n}{d+1}}\ \dist\bigl(f,V_d(A)\bigr).
\]
Consequently, if $c>0$ and $s$ are real numbers such that $\rej_d(f)\ge c\,n^{-s}\dist(f,V_d(A))$ holds for all $n\ge2d+2$ and all $f:S_n\to A$, then $s\ge d+1$, and if $s=d+1$ then $c\le(d+1)!\,4^{d+1}$.
\end{proposition}

\begin{proposition}\label{prop:char2}
Let $\F$ be a field of characteristic $2$, $d\ge1$, $n\ge2d+2$, and let $g(\sigma)\in\{0,1\}\subseteq\F$ be $1$ exactly when $\sigma$ is an odd permutation with $\sigma(l)=l$ for all $l\le d-1$. Then $\rej_d(g)=0$ and $g\notin V_d(\F)$.
\end{proposition}

\paragraph{Idea of the proof.} Fix $d$ of the $d+1$ transpositions. The test then compares a $d$-th derivative of $f$ at two permutations that agree on the $2d$ moved positions, so by Proposition~\ref{prop:zero} on a coset of $S_{n-2d}$ the $d$-th derivative is, except on a fraction $\eta$ of the cosets' points, a function $h$ of the $2d$ positions and their values only (the \emph{plurality table} of Section~\ref{sec:prelim}; $h$ is a function of $d$ \emph{rectangles}, each consisting of two positions and two values). The main step (Theorem~\ref{thm:ltg}) is local-to-global: $h$ agrees, except on a set of measure $O_d(\eta)$, with the $d$-th derivative of some $p\in V_d$. Then $f-p$ nearly passes the test of degree $d-1$, and induction on $d$ finishes; Proposition~\ref{prop:zero} is applied once in each degree from $d$ down to $0$, and each application loses a factor of order $n$. Section~\ref{sec:prelim} sets up the tables, Section~\ref{sec:one} treats the degree-one case (Theorem~\ref{thm:one}) directly, Section~\ref{sec:ltg} proves Theorem~\ref{thm:ltg} with the kernel theorem (Theorem~\ref{thm:ker}, Appendix~\ref{app:ker}), and Section~\ref{sec:proofs} runs the induction. The potential of $p$ is read off $h$ by a cone: the coefficient at cells $(i_1,x_1),\dots,(i_d,x_d)$ is the value of $h$ at the $d$ rectangles with positions $i_j,c_j$ and values $x_j,w_j$, for fixed base cells $(c_j,w_j)$.

\paragraph{Credit and priority.} The description of degree on $S_n$ by isotypic components is due to Ellis, Friedgut and Pilpel \cite[Theorem~7]{EFP}. Proposition~\ref{prop:zero} is the spectral gap of the random transposition walk, from the character formulas of Diaconis and Shahshahani \cite{DS81}, applied to level sets. The representation theory in Appendix~\ref{app:ker} is that of James's book \cite{Jam78}. To our knowledge, Theorems~\ref{thm:main}, \ref{thm:large}, \ref{thm:one} and~\ref{thm:ltg} have not been stated before; Theorem~\ref{thm:ker} assembles standard representation theory, and we prove it because we need it in characteristic $p>m$.

\section{Derivative tables}\label{sec:prelim}

Throughout, $A$ is an abelian group.

\paragraph{Rectangles and configurations.} A \emph{rectangle} $R=(a\ b;\,y\ z)$ consists of two distinct positions $a,b$ and two distinct values $y,z$. Its \emph{corners} are the cells $(a,y),(b,z)$, with sign $+1$, and $(a,z),(b,y)$, with sign $-1$; we write $\alpha\in R$ for a corner and $\sgn_R(\alpha)$ for its sign. A \emph{$d$-configuration} is a tuple $T=(R_1,\dots,R_d)$ of rectangles $R_j=(a_j\ b_j;\,y_j\ z_j)$ whose $2d$ positions are distinct and whose $2d$ values are distinct; $\pos(T)$ and $\val(T)$ are these sets. A permutation $\sigma$ \emph{extends} $T$ if $\sigma(a_j)=y_j$ and $\sigma(b_j)=z_j$ for all $j$; the set $C_T$ of such $\sigma$ is a left coset of the group of permutations of $[n]\setminus\pos(T)$. For $\sigma\in S_n$ and disjoint transpositions $\tau_j=(a_j\ b_j)$ let $T_\sigma(\tau_1,\dots,\tau_d)$ be the configuration with $R_j=(a_j\ b_j;\,\sigma(a_j)\ \sigma(b_j))$, which $\sigma$ extends.

An \emph{ordered $d$-function} is a function $B$ on the set $\cD^{\mathrm{ord}}_d$ of $d$-tuples of cells with distinct positions and distinct values. Its \emph{derivative} at a $d$-configuration is
\[
\delta^dB(T)=\sum_{\alpha_1\in R_1,\dots,\alpha_d\in R_d}\ \prod_{j=1}^d\sgn_{R_j}(\alpha_j)\ B(\alpha_1,\dots,\alpha_d).
\]
A $d$-potential $Q$ is identified with the symmetric ordered function $(\alpha_1,\dots,\alpha_d)\mapsto Q(\{\alpha_1,\dots,\alpha_d\})$, which defines $\delta^dQ$. We say that an ordered function \emph{misses a coordinate} if for some $s$ its value does not depend on the position of its $s$-th argument, or does not depend on the value of its $s$-th argument. If $B$ misses a coordinate then $\delta^dB=0$: when $B$ does not depend on the position of the $s$-th argument, the corners $(a_s,y_s)$ and $(b_s,y_s)$ of $R_s$ contribute with opposite signs, and so do $(b_s,z_s)$ and $(a_s,z_s)$; values are symmetric.

\begin{definition}\label{def:table}
A \emph{$d$-table} is a function $h$ from $d$-configurations to $A$ such that (S1) $h$ is invariant under permuting the rectangles of $T$; (S2) replacing one rectangle $(a\ b;\,y\ z)$ of $T$ by $(b\ a;\,z\ y)$ leaves $h(T)$ unchanged; (S3) replacing it by $(a\ b;\,z\ y)$ changes the sign of $h(T)$.
\end{definition}

For a potential $Q$, $\delta^dQ$ is a $d$-table. A table or potential \emph{on a block} $P\times U$ ($P$ a set of positions, $U$ a set of values) is one defined on the configurations, respectively the sets of cells, inside $P\times U$; for a block $E$, $\cD^{\mathrm{ord}}_d(E)$ is the set of tuples in $\cD^{\mathrm{ord}}_d$ with all cells in $E$.

\begin{lemma}\label{lem:basic}
Let $d\ge1$ and $n\ge2d$.
\begin{enumerate}[(a)]
\item For every $d$-potential $Q$, every $d$-configuration $T$ and every $\sigma$ extending $T$,
\[\partial_{(a_1\,b_1)}\cdots\partial_{(a_d\,b_d)}\,p_Q(\sigma)=\delta^dQ(T).\]
\item For every $g\in V_{d-1}(A)$ and all pairwise disjoint transpositions $\tau_1,\dots,\tau_d$: $\partial_{\tau_1}\cdots\partial_{\tau_d}g=0$.
\item For every $g\in V_{d-1}(A)$, every $\sigma\in S_n$ and every set $B$ of $d+1$ positions: $\sum_{\rho}\sgn(\rho)\,g(\sigma\rho)=0$, the sum over all permutations $\rho$ of $B$.
\end{enumerate}
\end{lemma}

Lemma~\ref{lem:basic}, and Lemma~\ref{lem:tri} below, are proved in Appendix~\ref{app:local}. In (a), the sets of cells whose positions miss one of the pairs $\{a_j,b_j\}$ cancel; (b) and (c) hold because a set of $d-1$ cells misses one of $d$ disjoint transpositions, and two of $d+1$ positions.

\paragraph{The derivative table of a function.} Let $d\ge1$, $n\ge2d$ and $f:S_n\to A$. For a $d$-configuration $T$ let $G_T$ be the function $\partial_{(a_1\,b_1)}\cdots\partial_{(a_d\,b_d)}f$ on the coset $C_T$. Since $\partial_\tau f(\sigma\tau)=-\partial_\tau f(\sigma)$, the map $\sigma\mapsto\sigma\,(a_j\ b_j)$ is a bijection from $C_T$ to $C_{T'}$ with $G_{T'}(\sigma\,(a_j\ b_j))=-G_T(\sigma)$, where $T'$ is $T$ changed as in (S3) in the $j$-th rectangle; the changes (S1) and (S2) alter neither $C_T$ nor $G_T$. The changes (S1)--(S3) generate a group that acts on configurations without fixed points and with a well-defined sign, so we may choose, on one configuration of each orbit and then by transport, a most frequent value $h_f(T)\in A$ of $G_T$ on $C_T$ in such a way that $h_f$ is a $d$-table. (Concretely, if $T'$ arises from $T$ by such changes, then $G_{T'}$ is $\pm G_T$ composed with a bijection from $C_{T'}$ to $C_T$, so the same sign times a most frequent value of $G_T$ is a most frequent value of $G_{T'}$; the only freedom is the choice among tied values.) We call $h_f$ a \emph{plurality table} of $f$ and put
\[
\eta_d(f)=\Pr\bigl[G_T(\sigma)\ne h_f(T)\bigr],\qquad T=T_\sigma(\tau_1,\dots,\tau_d),
\]
for $\sigma$ uniform and $(\tau_1,\dots,\tau_d)$ a uniform ordered tuple of pairwise disjoint transpositions. If the two points of each $\tau_j$ are listed in a uniformly random order, then $T$ is a uniform $d$-configuration and, given $T$, $\sigma$ is uniform in $C_T$; the order does not matter, since changes of type (S2) alter neither $G_T$ nor $h_f$.

\begin{lemma}\label{lem:coset}
For $d\ge1$, $n\ge2d+2$ and $f:S_n\to A$: $\ \rej_d(f)\ge\dfrac{2}{n-2d-1}\,\eta_d(f)$.
\end{lemma}

This is Proposition~\ref{prop:zero} applied on each coset $C_T$; both are proved in Appendix~\ref{app:local}.

\begin{definition}\label{def:tri}
A \emph{triangle instance} is $I=(a,b,c;\,y,z,v;\,T')$ with $T'$ a $(d-1)$-configuration, $a,b,c$ distinct positions outside $\pos(T')$ and $y,z,v$ distinct values outside $\val(T')$. A $d$-table $h$ \emph{satisfies} $I$ if
\[
h\bigl((a\ c;\,y\ v),T'\bigr)=h\bigl((a\ b;\,y\ z),T'\bigr)+h\bigl((b\ c;\,y\ v),T'\bigr)+h\bigl((a\ b;\,z\ v),T'\bigr).
\]
A \emph{uniform} instance has $(a,b,c,\pos(T'))$ a uniform injective tuple of $2d+1$ positions and, independently, its values a uniform injective tuple of $2d+1$ values. By (S1) we also speak of an instance \emph{in slot $j$}, in which the varying rectangle is the $j$-th one. For $d=1$, $T'$ is empty and the relation reads $h(a\ c;\,y\ v)=h(a\ b;\,y\ z)+h(b\ c;\,y\ v)+h(a\ b;\,z\ v)$; the table $h=\delta^1B$ of every function $B$ on cells satisfies it (Lemma~\ref{lem:tri}(a)).
\end{definition}

\begin{lemma}\label{lem:tri}
Let $d\ge1$ and $n\ge2d+1$. (a) For every ordered $d$-function $B$, $\delta^dB$ satisfies the displayed relation of every triangle instance. (b) For every $f:S_n\to A$, a uniform triangle instance is violated by a plurality table $h_f$ with probability at most $4\,\eta_d(f)$.
\end{lemma}

Part (b) comes from the identity $(a\ b)(b\ c)(a\ b)=(a\ c)$: a derivative along $(a\ c)$ is a sum of three derivatives along $(a\ b)$ and $(b\ c)$ at three points.

\section{Degree one}\label{sec:one}

For $d=1$ write $h_{ab}(y,z)=h(a\ b;\,y\ z)$; by (S2) and (S3), $h_{ba}(y,z)=h_{ab}(z,y)=-h_{ab}(y,z)$. For a function $B$ on cells, $\delta B_{ab}(y,z)=B(a,y)+B(b,z)-B(a,z)-B(b,y)$.

\begin{definition}\label{def:twelve}
Let $(p_1,p_2,p_3)$ be distinct positions and $(w;u_1,u_2,u_3)$ distinct values. The \emph{twelve instances} $L(p_1,p_2,p_3;\,w;\,u_1,u_2,u_3)$ are the triangle instances $(a,b,c;\,w,u,u')$ of degree one with $(a,b,c)=(p_1,p_2,p_3)$ and $(u,u')$ any of the six ordered pairs of distinct elements of $\{u_1,u_2,u_3\}$, and those with $(a,b,c)\in\{(p_2,p_3,p_1),(p_3,p_1,p_2)\}$ and $(u,u')\in\{(u_1,u_2),(u_2,u_3),(u_3,u_1)\}$.
\end{definition}

\begin{lemma}\label{lem:local}
Let $A$ have no element of order $2$, let $P=\{p_1,p_2,p_3\}$, $U=\{w,u_1,u_2,u_3\}$, and let $h$ be a $1$-table on $P\times U$ that satisfies the twelve instances $L(p_1,p_2,p_3;\,w;\,u_1,u_2,u_3)$. Then for every $c\in P$, $h=\delta B_c$ on $P\times U$, where $B_c(i,u)=h_{ic}(u,w)$ if $i\ne c$ and $u\ne w$, and $B_c(i,u)=0$ otherwise.
\end{lemma}

The proof is in Appendix~\ref{app:local}.
The hypothesis on $A$ cannot be dropped: over $\F_2$ the table $h$ that is $1$ at every rectangle satisfies every triangle instance, and it is not $\delta B$ for any $B$, because for three values $y_1,y_2,y_3$ the sum $\delta B_{ab}(y_1,y_2)+\delta B_{ab}(y_2,y_3)+\delta B_{ab}(y_1,y_3)$ is $0$ in characteristic $2$, while the three values of $h$ sum to $1$.

Theorem~\ref{thm:one} is proved in Appendix~\ref{app:local}: a random rectangle and a random base cell are completed to a block of $3$ positions and $4$ values, Lemma~\ref{lem:local} is applied there, and Proposition~\ref{prop:zero} finishes.

\section{Local-to-global in degree at least two}\label{sec:ltg}

For integers $e\ge k\ge0$ write $(e)_k=e(e-1)\cdots(e-k+1)$.

\begin{theorem}\label{thm:ltg}
Let $d\ge2$, $e_d=d(2^d+1)$, $n_d=e_d+d+1$, $N_d=\bigl((e_d)_{2d}\bigr)^2/2^d$ and
\[
\overline K_d(n)=16\,d!\,(4^d-1)+\frac{64\,d^2\,(4^d-1)\,N_d}{n}.
\]
For every $n\ge n_d$, every field $\F$ of characteristic $0$ or of characteristic greater than $3d$, every $f:S_n\to\F$ and every plurality table $h_f$ of $f$, there is a $d$-potential $S$ with values in $\F$ such that, for a uniform $d$-configuration $T$,
\[
\Pr\bigl[\delta^dS(T)\ne h_f(T)\bigr]\ \le\ \overline K_d(n)\,\eta_d(f).
\]
\end{theorem}

\paragraph{Plan.} For $d=1$ the potential is read off $h$ at the rectangles through a base cell (Lemma~\ref{lem:local}). Lemma~\ref{lem:shrink}(a) is the $d$-fold version: if $h$ satisfies the triangle instances near $T$, then $h(T)$ is the signed sum of the values of $h$ at the rectangles through base cells $(c_j,w_j)$, so $h$ agrees at $T$ with $\delta^dB$ for $B(\alpha)=h(\anch(\alpha))$. This breaks down when a cell of $\alpha$ meets a base cell. Section~\ref{sec:frames} replaces the base cells by a forest of special symbols and a formal rewriting rule that turns tuples with repeated entries into combinations of tuples with distinct entries; this gives, for every $\alpha$, a linear expression $F_\alpha[Q]$ in the values of a potential $Q$ that equals $\delta^dQ(\anch(\alpha))$ in the good case (Lemma~\ref{lem:cone}). Section~\ref{sec:kernel} shows with the kernel theorem that $F_\alpha[Q]$ depends on $Q$ only through $\delta^dQ$ on a block of side $3d$, so that it can be evaluated on $h$ itself (Corollary~\ref{cor:comp}). Section~\ref{sec:ltgproof} defines the potential $S$ from these values and bounds the probability that $\delta^dS\ne h$.\par\medskip\noindent For a permutation $\pi$ of $[d]$, a configuration $T=(R_1,\dots,R_d)$ and an ordered function $B$ write $T^\pi=(R_{\pi(1)},\dots,R_{\pi(d)})$, $(B\circ\pi)(\alpha_1,\dots,\alpha_d)=B(\alpha_{\pi(1)},\dots,\alpha_{\pi(d)})$ and, when $d!$ is invertible, $\Sym B=\frac1{d!}\sum_\pi B\circ\pi$. Renaming the corners gives $\delta^d(B\circ\pi)(T)=\delta^dB(T^\pi)$, hence
\begin{equation}\label{eq:sym}
\delta^d(\Sym B)(T)=\frac1{d!}\sum_{\pi}\delta^dB(T^\pi).
\end{equation}

\subsection{Exactness on a block from triangle relations}

Let $T=(R_1,\dots,R_d)$ with $R_j=(a_j\ b_j;\,y_j\ z_j)$, let $c_1,\dots,c_d$ be distinct positions outside $\pos(T)$ and $w_1,\dots,w_d,e$ distinct values outside $\val(T)$. For a cell $\alpha=(i,x)$ put $\anch_j(\alpha)=(i\ c_j;\,x\ w_j)$, the rectangle with corners $\alpha$ and $(c_j,w_j)$ (the \emph{anchor} of $\alpha$ in slot $j$). The list $\Lambda(T;c,w,e)$ consists, for every $j\in[d]$ and every choice of corners $\alpha_1\in R_1,\dots,\alpha_{j-1}\in R_{j-1}$, of the twelve instances $L(a_j,b_j,c_j;\,w_j;\,y_j,z_j,e)$ of Definition~\ref{def:twelve}, taken in slot $j$ with the other rectangles
\[
T'=\bigl(\anch_1(\alpha_1),\dots,\anch_{j-1}(\alpha_{j-1}),R_{j+1},\dots,R_d\bigr).
\]
All symbols of each instance are distinct, and $\Lambda(T;c,w,e)$ has $\sum_{j=1}^d12\cdot4^{j-1}=4(4^d-1)$ instances.

\begin{lemma}\label{lem:shrink}
Let $A$ have no element of order $2$ and let $h$ be a $d$-table with values in $A$.
\begin{enumerate}[(a)]
\item If $h$ satisfies every instance of $\Lambda(T;c,w,e)$, then
\[
h(T)=\sum_{\alpha_1\in R_1,\dots,\alpha_d\in R_d}\ \prod_{j=1}^d\sgn_{R_j}(\alpha_j)\ h\bigl(\anch_1(\alpha_1),\dots,\anch_d(\alpha_d)\bigr).
\]
\item Let $A=\F$ be a field in which $d!\ne0$, let $E=P\times U$ be a block, $c_1,\dots,c_d\notin P$ and $w_1,\dots,w_d,e\notin U$, and let $\mathcal T$ be a set of $d$-configurations in $E$ that contains, for every $d$-configuration in $E$, one obtained from it by changes of type \textup{(S2)}. If $h$ satisfies every instance of $\Lambda(T;c,w,e)$ for every $T\in\mathcal T$, then $h=\delta^dQ_0$ on $E$ for the potential $Q_0=\Sym B$ on $E$, where $B(\alpha_1,\dots,\alpha_d)=h(\anch_1(\alpha_1),\dots,\anch_d(\alpha_d))$.
\end{enumerate}
\end{lemma}

The proof, in Appendix~\ref{app:local}, applies Lemma~\ref{lem:local} in one slot at a time.

\subsection{Frames, the extension of a potential, and the cone}\label{sec:frames}

Let $\Fo$ be the forest with $d$ roots $r_1,\dots,r_d$ in which every node $q$ has exactly two children, $q^*$ and $q^\circ$; roots have depth $0$. The nodes of depth at most $d-1$ number $t_d=d(2^d-1)$. A \emph{frame} is a pair of injective maps from these nodes to the positions and to the values; their images are the \emph{special} positions and values, and $c_j$, $w_j$ are the images of $r_j$ (the \emph{root} position and value of slot $j$). Fix a frame. We identify each node of depth at most $d-1$ with its special position, so that the \emph{position symbols} are the elements of $[n]$ and the nodes of depth at least $d$; value symbols are defined in the same way. The nodes of depth at least $d$ are formal symbols, not elements of $[n]$; they let the recursion~\eqref{eq:rule} below run, and by Lemma~\ref{lem:ext}(ii) they never occur in the tuples used later.

A tuple of position symbols is \emph{admissible} if every symbol occurring in it more than once is a node of $\Fo$. For an admissible $k$-tuple $a$ we define a formal integer combination $X_k(a)$ of $k$-tuples with distinct entries. If the entries of $a$ are distinct, $X_k(a)=a$. Otherwise let $(k_0,l_0)$ be the lexicographically smallest pair $k_0<l_0$ with $a_{k_0}=a_{l_0}$, let $q$ be this common symbol, and put
\begin{equation}\label{eq:rule}
X_k(a)=X_k\bigl(a[l_0\leftarrow q^*]\bigr)+X_k\bigl(a[k_0\leftarrow q^\circ]\bigr)-X_k\bigl(a[k_0\leftarrow q^\circ,\ l_0\leftarrow q^*]\bigr),
\end{equation}
where $a[l\leftarrow s]$ is $a$ with entry $l$ replaced by $s$. The three tuples are admissible, and the recursion ends (Lemma~\ref{lem:term}). The same definition is used for value symbols. For example, $X_2(q,q)=(q,q^*)+(q^\circ,q)-(q^\circ,q^*)$; if a function $\varphi$ of pairs does not depend on one of its two coordinates, then $\varphi(q,q^*)+\varphi(q^\circ,q)-\varphi(q^\circ,q^*)=\varphi(q,q)$, which is the case $k=2$ of the deletion identity of Lemma~\ref{lem:ext}(i). For a tuple $u$ with distinct entries, $X_k(a)_u$ is the coefficient of $u$ in $X_k(a)$, and $\del_s$ deletes the $s$-th entry of every tuple of a formal combination.

Let $\alpha=(\alpha_1,\dots,\alpha_d)\in\cD^{\mathrm{ord}}_d$, $\alpha_j=(i_j,x_j)$. For $J\subseteq[d]$ let $a^J$ be the position tuple with $a^J_j=c_j$ for $j\in J$ and $a^J_j=i_j$ otherwise, and $v^J$ the value tuple with $v^J_j=w_j$ for $j\in J$ and $v^J_j=x_j$ otherwise. These tuples are admissible, since the $i_j$ are distinct and the $c_j$ are distinct. Let $\Pi_\alpha$ be the set of position symbols that occur in $a^J$ or in a tuple met in the recursion~\eqref{eq:rule} for $X_d(a^J)$, over all $J\subseteq[d]$, and $\Upsilon_\alpha$ the corresponding set of value symbols.

\begin{lemma}\label{lem:ext}
\begin{enumerate}[(i)]
\item For every admissible $k$-tuple $a$ with $k\ge1$ and every $s\in[k]$: $\del_sX_k(a)=X_{k-1}(\del_sa)$.
\item For every $\alpha\in\cD^{\mathrm{ord}}_d$, $\Pi_\alpha$ consists of the positions $i_1,\dots,i_d$ and of special positions, and $|\Pi_\alpha|\le3d$; likewise $\Upsilon_\alpha$ consists of $x_1,\dots,x_d$ and of special values, and $|\Upsilon_\alpha|\le3d$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:ext}. Now let $E$ be a block containing $\Pi_\alpha\times\Upsilon_\alpha$ and $B$ an ordered $d$-function on $E$. For $J,J'\subseteq[d]$ put
\[
\widetilde B_{J,J'}(\alpha)=\sum_{u,v}X_d(a^J)_u\,X_d(v^{J'})_v\ B\bigl((u_1,v_1),\dots,(u_d,v_d)\bigr),\qquad
F_\alpha[B]=\sum_{J,J'\subseteq[d]}(-1)^{|J|+|J'|}\,\widetilde B_{J,J'}(\alpha).
\]
By Lemma~\ref{lem:ext}(ii) only values of $B$ at cells of $\Pi_\alpha\times\Upsilon_\alpha$ enter. For a potential $Q$, $F_\alpha[Q]$ is $F_\alpha$ of the symmetric ordered function of $Q$. We call $\alpha$ \emph{clean} if no $i_j$ is a root position and no $x_j$ is a root value, and then put $\anch(\alpha)=(\anch_1(\alpha_1),\dots,\anch_d(\alpha_d))$ with $\anch_j(\alpha_j)=(i_j\ c_j;\,x_j\ w_j)$.

\begin{lemma}\label{lem:cone}
Let $\alpha\in\cD^{\mathrm{ord}}_d$, let $E$ be a block containing $\Pi_\alpha\times\Upsilon_\alpha$ and $B$ an ordered $d$-function on $E$ with values in an abelian group.
\begin{enumerate}[(a)]
\item If $B$ misses a coordinate, then $F_\alpha[B]=0$.
\item Suppose $E$ contains all special positions and values, so that $F_{\alpha'}[B]$ is defined for every $\alpha'\in\cD^{\mathrm{ord}}_d(E)$, and let $F_\bullet[B]$ be the ordered function $\alpha'\mapsto F_{\alpha'}[B]$ on $E$. Then $\delta^d(F_\bullet[B])=\delta^dB$ on $E$. If moreover $B$ is the symmetric function of a potential $Q$ with values in a field in which $d!\ne0$, then $\delta^d(\Sym F_\bullet[Q])=\delta^dQ$ on $E$.
\item If $\alpha$ is clean, then $F_\alpha[B]=\delta^dB(\anch(\alpha))$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:ext}. Part (a) is where the deletion identity of Lemma~\ref{lem:ext}(i) is used: it makes the extension of a function that misses a coordinate miss the same coordinate.

\subsection{The kernel of the derivative map, and reading the cone off a table}\label{sec:kernel}

For a block $E$ and a field $\F$ let $\Pot_d(E)$ be the space of $d$-potentials on $E$ with values in $\F$ and, when $d!\ne0$ in $\F$, let $M_d(E)$ be the set of potentials $\Sym B$ with $B$ a sum of ordered $d$-functions on $E$ each of which misses a coordinate. By Section~\ref{sec:prelim} and~\eqref{eq:sym}, $\delta^dQ=0$ on $E$ for every $Q\in M_d(E)$. On square blocks there are no other potentials with this property:

\begin{theorem}\label{thm:ker}
Let $d\ge1$, $m\ge2d$, let $\F$ be a field of characteristic $0$ or of characteristic greater than $m$, and let $E$ be a block with $m$ positions and $m$ values. For $Q\in\Pot_d(E)$, $\delta^dQ=0$ on $E$ if and only if $Q\in M_d(E)$. Moreover
\[
\dim\Pot_d(E)/M_d(E)=\sum_{\mu\vdash d}\bigl(f^{(m-d,\mu)}\bigr)^2,
\]
where $f^\lambda$ is the number of standard Young tableaux of shape $\lambda$ and $(m-d,\mu)$ is $\mu$ with a first row of length $m-d$ added.
\end{theorem}

The proof is in Appendix~\ref{app:ker}.

\begin{corollary}\label{cor:comp}
Let $d\ge2$, let $\F$ have characteristic $0$ or greater than $3d$, fix a frame and $\alpha\in\cD^{\mathrm{ord}}_d$, and let $E_\alpha=P_\alpha\times U_\alpha$ be a block with $|P_\alpha|=|U_\alpha|=3d$, $\Pi_\alpha\subseteq P_\alpha$ and $\Upsilon_\alpha\subseteq U_\alpha$. Then there is a linear functional $\lambda_\alpha$ on the $\F$-valued functions on the $d$-configurations in $E_\alpha$ such that $F_\alpha[Q]=\lambda_\alpha\bigl(\delta^dQ|_{E_\alpha}\bigr)$ for every $\F$-valued potential $Q$ on a block containing $E_\alpha$. If $\alpha$ is clean, $\lambda_\alpha$ may be taken to be evaluation at $\anch(\alpha)$.
\end{corollary}

\begin{proof}
$Q\mapsto F_\alpha[Q]$ depends only on $Q|_{E_\alpha}$ and is a linear functional on $\Pot_d(E_\alpha)$. It vanishes on $M_d(E_\alpha)$: if $B$ is a sum of ordered functions missing a coordinate, so is each $B\circ\pi$, and $F_\alpha[\Sym B]=\frac1{d!}\sum_\pi F_\alpha[B\circ\pi]=0$ by Lemma~\ref{lem:cone}(a). By Theorem~\ref{thm:ker} with $m=3d$ it vanishes on the kernel of $\delta^d$ on $\Pot_d(E_\alpha)$, so it factors through $\delta^d$; extend the resulting functional on the image of $\delta^d$ to all functions on configurations. The clean case is Lemma~\ref{lem:cone}(c); the cells of $\anch(\alpha)$ lie in $\Pi_\alpha\times\Upsilon_\alpha$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:ltg}}\label{sec:ltgproof}

Let $h=h_f$ and $\eta=\eta_d(f)$. Choose a frame uniformly at random, independently of everything else; this is possible since $t_d\le n$. Since $d\ge2$ we have $t_d\ge3d$, so for every $\alpha\in\cD^{\mathrm{ord}}_d$ there is a block $E_\alpha$ as in Corollary~\ref{cor:comp} whose positions are among $i_1,\dots,i_d$ and the special positions and whose values are among $x_1,\dots,x_d$ and the special values. Fix such blocks and functionals $\lambda_\alpha$, with $\lambda_\alpha$ the evaluation at $\anch(\alpha)$ for clean $\alpha$, and define
\[
B(\alpha)=\lambda_\alpha\bigl(h|_{E_\alpha}\bigr),\qquad S=\Sym B.
\]
Call a configuration $T$ \emph{clean} if no position of $T$ is a root position and no value of $T$ is a root value.

\emph{Step 1: exact blocks.} Let $E$ be a block that contains all special positions and values, and suppose $h=\delta^dQ_0$ on $E$ for a potential $Q_0$ on $E$. Then $\delta^dS(T)=h(T)$ for every configuration $T$ in $E$. Indeed, for $\alpha\in\cD^{\mathrm{ord}}_d(E)$ we have $E_\alpha\subseteq E$ and $B(\alpha)=\lambda_\alpha(\delta^dQ_0|_{E_\alpha})=F_\alpha[Q_0]$ by Corollary~\ref{cor:comp}, so $\delta^dS(T)=\delta^d(\Sym F_\bullet[Q_0])(T)=\delta^dQ_0(T)=h(T)$ by Lemma~\ref{lem:cone}(b).

\emph{Step 2: clean configurations.} Let $T$ be clean and let $e$ be a uniform value outside $\val(T)\cup\{w_1,\dots,w_d\}$. Every tuple of corners of $T^\pi$ is clean, so there $B(\alpha)=h(\anch(\alpha))$. If $h$ satisfies $\Lambda(T^\pi;c,w,e)$ for every permutation $\pi$ of $[d]$, with $c_j,w_j$ the root positions and values, then Lemma~\ref{lem:shrink}(a) gives $h(T^\pi)=\delta^dB(T^\pi)$ for every $\pi$, and by~\eqref{eq:sym} and (S1), $\delta^dS(T)=\frac1{d!}\sum_\pi h(T^\pi)=h(T)$. Conditionally on $T$ being clean, the positions of $T$ followed by $c_1,\dots,c_d$ form a uniform injective tuple, and so do the values of $T$ followed by $w_1,\dots,w_d,e$, independently. Each instance in the lists is given by a fixed choice of entries of these tuples, so it is a uniform triangle instance and is violated with probability at most $4\eta$ (Lemma~\ref{lem:tri}). There are $d!\cdot4(4^d-1)$ instances, so
\[
\Pr\bigl[T\text{ clean and }\delta^dS(T)\ne h(T)\bigr]\le16\,d!\,(4^d-1)\,\eta.
\]

\emph{Step 3: the remaining configurations.} Each of the $2d$ positions of $T$ is a root position with probability $d/n$, and likewise for values, so $T$ fails to be clean with probability at most $4d^2/n$. Let $E(T)$ be the block whose positions are those of $T$ and the special positions and whose values are those of $T$ and the special values. It has at most $2d+t_d=e_d$ positions and at most $e_d$ values, and it contains $T$. Choose uniformly at random distinct positions $c'_1,\dots,c'_d$ outside $E(T)$ and distinct values $w'_1,\dots,w'_d,e'$ outside $E(T)$; this is possible since $n\ge e_d+d+1$. Let $\mathcal T$ be a set of representatives of the $d$-configurations in $E(T)$ under changes of type (S2), chosen by a rule that refers to the symbols of $E(T)$ only through their names as positions and values of $T$ and as images of nodes; it has at most $N_d$ elements, since a block with at most $e_d$ positions and $e_d$ values has at most $((e_d)_{2d})^2$ configurations, in orbits of size $2^d$ under (S2). No other property of $\mathcal T$ is used; the rule only ensures that, given the pattern below, each instance in the lists is a fixed function of the named symbols. If $h$ satisfies $\Lambda(T'';c',w',e')$ for every $T''\in\mathcal T$, then $h=\delta^dQ_0$ on $E(T)$ by Lemma~\ref{lem:shrink}(b) ($d!\ne0$ and $2\ne0$ in $\F$), and $\delta^dS(T)=h(T)$ by Step~1. Condition on the \emph{pattern} of $T$ and the frame, that is, on which positions of $T$ equal which special positions and which values of $T$ equal which special values. Given the pattern, the distinct positions of $E(T)$, listed by name and followed by $c'_1,\dots,c'_d$, form a uniform injective tuple, and so do the values followed by $w'_1,\dots,w'_d,e'$, independently. Hence every instance in the lists is a uniform triangle instance, and
\[
\Pr\bigl[T\text{ not clean and }\delta^dS(T)\ne h(T)\bigr]\le\frac{4d^2}{n}\cdot N_d\cdot4(4^d-1)\cdot4\eta.
\]

Adding the two bounds, the probability over $T$ and the frame that $\delta^dS(T)\ne h(T)$ is at most $\overline K_d(n)\eta$. Some frame does at least as well as the average, and its potential $S$ proves the theorem. \qed

\section{Proofs of the two main theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Put $n_1=4$. We prove by induction on $d\ge1$ that for every $n\ge n_d$, every field $\F$ of characteristic $0$ or greater than $3d$, and every $f:S_n\to\F$,
\[\rej_d(f)\ge c'_d\,n^{-(d+1)}\,\dist\bigl(f,V_d(\F)\bigr).\]
For $d=1$ this is Theorem~\ref{thm:one}, since $(n-1)(n-3)\le n^2$ and $2\ne0$ in $\F$. Let $d\ge2$, let $S$ be the potential of Theorem~\ref{thm:ltg} and $g=f-p_S$. Let $\sigma\in S_n$, let $\tau_1,\dots,\tau_d$ be disjoint transpositions, and let $T$ be the configuration $T_\sigma(\tau_1,\dots,\tau_d)$. Then Lemma~\ref{lem:basic}(a) gives
\[\partial_{\tau_1}\cdots\partial_{\tau_d}\,g(\sigma)=G_T(\sigma)-\delta^dS(T),\]
which is nonzero only if $G_T(\sigma)\ne h_f(T)$ or $h_f(T)\ne\delta^dS(T)$. Hence
\[
\rej_{d-1}(g)\le\bigl(1+\overline K_d(n)\bigr)\eta_d(f)\le\bigl(1+\overline K_d(n_d)\bigr)\eta_d(f).
\]
The induction hypothesis applies to $g$, because $n\ge n_d>n_{d-1}$ and $3d>3(d-1)$, and gives $\dist(g,V_{d-1}(\F))\le n^d\rej_{d-1}(g)/c'_{d-1}$. Since $p_S+V_{d-1}(\F)\subseteq V_d(\F)$, we have $\dist(f,V_d(\F))\le\dist(g,V_{d-1}(\F))$, and $\eta_d(f)\le\frac{n-2d-1}2\rej_d(f)$ by Lemma~\ref{lem:coset}. Together, with $n-2d-1\le n$ and the definition of $c'_d$,
\begin{align*}
\dist(f,V_d(\F))&\le\frac{n^d\,(n-2d-1)\,\bigl(1+\overline K_d(n_d)\bigr)}{2\,c'_{d-1}}\ \rej_d(f)\\
&\le\frac{n^{d+1}\bigl(1+\overline K_d(n_d)\bigr)}{2\,c'_{d-1}}\ \rej_d(f)=\frac{n^{d+1}}{c'_d}\,\rej_d(f).\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $d=0$, Proposition~\ref{prop:zero} gives the bound with $c_0=2$. For $d=1$ the field has no element of additive order $2$, since its characteristic is $0$ or greater than $n\ge4$, and Theorem~\ref{thm:one} gives $c_1=4/49$. Let $d\ge2$. If $n\ge n_d$, the characteristic is $0$ or greater than $n>3d$, and Theorem~\ref{thm:large} applies. Let $2d+2\le n<n_d$ and suppose $f\notin V_d(\F)$. By Lemma~\ref{lem:exact} of Appendix~\ref{app:ker}, applied with $m=n$ and with $d+1$ in place of $d$, some $(d+1)$-fold derivative of $f$ along pairwise disjoint transpositions is nonzero at some $\sigma$. The test has $n!\,(n)_{2d+2}/2^{d+1}$ equally likely outcomes, so $\rej_d(f)\ge2^{d+1}/(n!\,(n)_{2d+2})$, while $\dist(f,V_d(\F))\le1$. Hence the theorem holds with
\[
c_d=\min\Bigl(c'_d,\ \min_{2d+2\le n<n_d}\frac{2^{d+1}\,n^{d+1}}{n!\,(n)_{2d+2}}\Bigr).
\]
Finally, if the test accepts $f$ with probability $1$ then $\dist(f,V_d(\F))=0$, so $f\in V_d(\F)$; the converse is Lemma~\ref{lem:basic}(b) with $d+1$ in place of $d$.
\end{proof}

Propositions~\ref{prop:opt} and~\ref{prop:char2} are proved in Appendix~\ref{app:opt}.

\appendix

\section{Proofs for Sections~\ref{sec:prelim} and~\ref{sec:one}, and of Lemma~\ref{lem:shrink}}\label{app:local}

This appendix proves Lemmas~\ref{lem:basic}, \ref{lem:coset} and~\ref{lem:tri}, Proposition~\ref{prop:zero}, Lemma~\ref{lem:local}, Theorem~\ref{thm:one} and Lemma~\ref{lem:shrink}.

\begin{proof}[Proof of Lemma~\ref{lem:basic}]
(a) The left side is $\sum_{J\subseteq[d]}(-1)^{|J|}\sum_DQ(D)$, the inner sum over $D\in\cD_d$ inside $\Gamma(\sigma\tau_J)$, $\tau_J=\prod_{j\in J}\tau_j$, $\tau_j=(a_j\ b_j)$. Group the sets $D$ by their set $I$ of positions. If $I$ contains neither $a_j$ nor $b_j$ for some $j$, then $\sigma\tau_J$ and $\sigma\tau_{J\triangle\{j\}}$ agree on $I$ and the two terms cancel. Otherwise $I$, having $d$ elements, contains exactly one of $a_j,b_j$ for every $j$, say $i_j$; then $\sigma\tau_J(i_j)$ is $\sigma(i_j)$ for $j\notin J$ and is the other one of $y_j,z_j$ for $j\in J$, and the sign $(-1)^{|J|}$ is the product of the corner signs. This is $\delta^dQ(T)$.

(b) It suffices to take $g(\sigma)=g_0\cdot[D\subseteq\Gamma(\sigma)]$ with $D\in\cD_{d-1}$ and $g_0\in A$. Some $\tau_j$ moves no position of $D$, so $\partial_{\tau_j}g=0$, and the operators commute.

(c) For the same $g$, the set $B$ contains two positions $b,b'$ not used by $D$. Then $g(\sigma\rho)=g(\sigma\rho\,(b\ b'))$ for every $\rho$, while $\rho$ and $\rho\,(b\ b')$ have opposite signs.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:coset}]
Given $\tau_1,\dots,\tau_d$ and $T=T_\sigma(\tau_1,\dots,\tau_d)$, the transposition $\tau_{d+1}$ is uniform among the transpositions of $[n]\setminus\pos(T)$, $\sigma\tau_{d+1}\in C_T$, and the test value is $G_T(\sigma)-G_T(\sigma\tau_{d+1})$. Fix $\sigma_0\in C_T$. The function $\rho\mapsto G_T(\sigma_0\rho)$ on the group of permutations of the $n-2d\ge2$ points of $[n]\setminus\pos(T)$ is tested by the test of degree $0$. By Proposition~\ref{prop:zero} the conditional rejection probability is at least $\frac{2}{n-2d-1}$ times the fraction of $C_T$ on which $G_T$ differs from its most frequent value $h_f(T)$. Average over $T$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tri}]
(a) Both sides are sums over the corners $\alpha'$ of $T'$ of the same signed expressions in the first argument: the left side gives $B((a,y),\alpha')+B((c,v),\alpha')-B((a,v),\alpha')-B((c,y),\alpha')$, and on the right the terms at $(b,z)$, $(b,y)$, $(a,z)$ and $(b,v)$ cancel and the same four terms remain.

(b) Let $F'$ be the $(d-1)$-fold derivative of $f$ along the transpositions of $T'$; it commutes with right multiplication by $(a\ b)$, $(b\ c)$ and $(a\ c)$. Since $(a\ b)(b\ c)(a\ b)=(a\ c)$, telescoping gives, for every $\sigma$,
\[
\partial_{(a\,c)}F'(\sigma)=\partial_{(a\,b)}F'(\sigma)+\partial_{(b\,c)}F'(\sigma_2)+\partial_{(a\,b)}F'(\sigma_3),\qquad \sigma_2=\sigma\,(a\ b),\quad\sigma_3=\sigma\,(a\ b)(b\ c).
\]
Let $\sigma$ extend $T'$ with $\sigma(a)=y$, $\sigma(b)=z$, $\sigma(c)=v$. Then $\sigma_2$ maps $a,b,c$ to $z,y,v$ and $\sigma_3$ maps them to $z,v,y$, so the four terms are $G_{T_0}(\sigma)$, $G_{T_1}(\sigma)$, $G_{T_2}(\sigma_2)$ and $G_{T_3}(\sigma_3)$ for the four configurations $T_0,\dots,T_3$ of the instance, in the order of Definition~\ref{def:tri}. If each equals the value of $h_f$ at its configuration, $h_f$ satisfies $I$. For a uniform instance and $\sigma$ uniform among the permutations just described, each pair $(T_i,\sigma_i)$ is distributed as $(T_\sigma(\tau_1,\dots,\tau_d),\sigma)$ in the definition of $\eta_d$. A union bound over the four pairs gives $4\eta_d(f)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:zero}]
Let $K$ be the operator $Kg(\sigma)=\mathbb{E}_\tau\,g(\sigma\tau)$ on real functions on $S_n$, $\tau$ a uniform transposition. It is self-adjoint, and its eigenvalues are the character ratios $\chi^\lambda(\tau)/\chi^\lambda(1)$ over the partitions $\lambda$ of $n$ \cite[Corollary~3]{DS81}, which are monotone in the dominance order \cite[Lemma~10]{DS81}. Every $\lambda\ne(n)$ is dominated by $(n-1,1)$, whose character is the number of fixed points minus one, so the largest eigenvalue of $K$ on functions of mean zero is $(n-3)/(n-1)$ and $\langle g,(I-K)g\rangle\ge\frac2{n-1}\bigl(\mathbb{E}g^2-(\mathbb{E}g)^2\bigr)$ for every $g$, with $\langle g,g'\rangle=\mathbb{E}_\sigma g(\sigma)g'(\sigma)$. For $s\in\Sigma$ let $\mu_s=\Pr[f(\sigma)=s]$ and let $g_s$ be the indicator of $f=s$. Then $\Pr[g_s(\sigma)\ne g_s(\sigma\tau)]=2\langle g_s,(I-K)g_s\rangle\ge\frac4{n-1}\mu_s(1-\mu_s)$. An outcome with $f(\sigma)\ne f(\sigma\tau)$ is counted for exactly two values $s$, so
\[
\Pr[f(\sigma)\ne f(\sigma\tau)]=\tfrac12\sum_s\Pr[g_s(\sigma)\ne g_s(\sigma\tau)]\ \ge\ \tfrac2{n-1}\Bigl(1-\sum_s\mu_s^2\Bigr)\ \ge\ \tfrac2{n-1}\bigl(1-\max_s\mu_s\bigr).
\]
For the equality case, $f(\sigma)\ne f(\sigma\tau)$ requires $\tau=(1\ j)$, of probability $2/n$, and exactly one of $\sigma(1),\sigma(j)$ in $B$, of conditional probability $\frac{n}{2(n-1)}$; the product is $\frac1{n-1}=\frac2{n-1}\cdot\frac12$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:local}]
For distinct positions $a,b,c$ and distinct values $y,z,v$ put
\[
W_{abc}(y,v)=h_{ab}(y,v)+h_{bc}(y,v)+h_{ca}(y,v),\qquad V_{ab}(y,z,v)=h_{ab}(y,z)+h_{ab}(z,v)+h_{ab}(v,y).
\]
$W_{abc}$ is unchanged by cyclic rotation of $(a,b,c)$ and antisymmetric in $(y,v)$; $V_{ab}$ is alternating in $(y,z,v)$ and $V_{ba}=-V_{ab}$. Subtracting $h_{bc}(y,v)+h_{ab}(y,v)$ from both sides of the relation of the instance $(a,b,c;\,y,z,v)$ turns it into
\begin{equation}\label{eq:star}
-W_{abc}(y,v)=V_{ab}(y,z,v).
\end{equation}
Let $\omega(u)=W_{p_1p_2p_3}(w,u)$ and $x_{ab}(u,u')=V_{ab}(w,u,u')$, which is antisymmetric in $(u,u')$. The six instances with $(a,b,c)=(p_1,p_2,p_3)$ say $x_{p_1p_2}(u,u')=-\omega(u')$ for all $u\ne u'$ in $\{u_1,u_2,u_3\}$; so $x=x_{p_1p_2}$ satisfies $x(u,u')=x(u'',u')$ when $\{u,u',u''\}=\{u_1,u_2,u_3\}$. Using this and antisymmetry alternately,
\[
x(u_1,u_2)=x(u_3,u_2)=-x(u_2,u_3)=-x(u_1,u_3)=x(u_3,u_1)=x(u_2,u_1)=-x(u_1,u_2).
\]
As $A$ has no element of order $2$, $x(u_1,u_2)=0$, and the chain shows $x_{p_1p_2}=0$ identically; hence $\omega=0$. The three instances with $(a,b,c)=(p_2,p_3,p_1)$ give $x_{p_2p_3}(u,u')=-\omega(u')=0$ for one ordering of each pair $\{u,u'\}$, hence for all; likewise $x_{p_3p_1}=0$. With $V_{ba}=-V_{ab}$ this gives $V_{ab}(y,z,v)=0$ whenever $w\in\{y,z,v\}$. For $y,z,v\ne w$ the identity $V_{ab}(y,z,v)=V_{ab}(w,z,v)-V_{ab}(w,y,v)+V_{ab}(w,y,z)$, which uses only the antisymmetry of $h_{ab}$, gives $V_{ab}(y,z,v)=0$. So for all $a\ne b$ in $P$ and distinct $y,z,v\in U$:
\begin{equation}\label{eq:I1}
h_{ab}(y,z)+h_{ab}(z,v)+h_{ab}(v,y)=0.
\end{equation}
By~\eqref{eq:I1}, $W_{p_1p_2p_3}(y,v)=W_{p_1p_2p_3}(y,w)+W_{p_1p_2p_3}(w,v)=0$ for $y,v\ne w$, and $W_{p_1p_2p_3}(w,u)=\omega(u)=0$. Hence, for every ordering $(a,b,c)$ of $P$ and all $y\ne v$,
\begin{equation}\label{eq:I2}
h_{ab}(y,v)+h_{bc}(y,v)+h_{ca}(y,v)=0.
\end{equation}
Now fix $c\in P$. For $i\ne c$ and $y\ne z$ in $U$ we have $B_c(i,y)-B_c(i,z)=h_{ic}(y,z)$: by~\eqref{eq:I1} with $v=w$ if $y,z\ne w$, and by the definition of $B_c$ and antisymmetry if $w\in\{y,z\}$. Let $(a\ b;\,y\ z)$ be a rectangle in $P\times U$. If $a,b\ne c$, then $\delta B_{c,ab}(y,z)=h_{ac}(y,z)-h_{bc}(y,z)=h_{ac}(y,z)+h_{cb}(y,z)=h_{ab}(y,z)$ by~\eqref{eq:I2}. If $a=c$, then $\delta B_{c,ab}(y,z)=-h_{bc}(y,z)=h_{ab}(y,z)$; if $b=c$ it is $h_{ac}(y,z)=h_{ab}(y,z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Let $h=h_f$ be a plurality table and $\eta=\eta_1(f)$. By Lemma~\ref{lem:coset}, $\rej_1(f)\ge2\eta/(n-3)$. For a position $c$ and a value $w$ let $B_{c,w}(i,u)=h_{ic}(u,w)$ if $i\ne c$ and $u\ne w$, and $0$ otherwise.

\emph{Claim.} Let $(a,b)$ be a uniform ordered pair of distinct positions, $(y,z)$ a uniform ordered pair of distinct values, $c$ a uniform position and $w$ a uniform value, all independent. Then $\delta B_{c,w}$ and $h$ differ at $(a\ b;\,y\ z)$ with probability at most $48\eta$.

To see this, enlarge $\{a,b,c\}$ to a $3$-set $P$ by adding a uniform new position if $c\in\{a,b\}$, and $\{y,z,w\}$ to a $4$-set $U$ by adding one uniform new value, or two if $w\in\{y,z\}$. Order $P$ uniformly at random as $(p_1,p_2,p_3)$ and $U\setminus\{w\}$ as $(u_1,u_2,u_3)$. In each of the four cases ($c\in\{a,b\}$ or not, $w\in\{y,z\}$ or not), conditionally on the case, $(p_1,p_2,p_3)$ is a uniform injective triple of positions and $(w,u_1,u_2,u_3)$ an independent uniform injective quadruple of values (a uniform set completed by fresh uniform elements is a uniform set, and its uniform ordering is a uniform injective tuple). Hence each of the twelve instances $L(p_1,p_2,p_3;\,w;\,u_1,u_2,u_3)$ is a uniform triangle instance and is violated by $h$ with probability at most $4\eta$ (Lemma~\ref{lem:tri}), so some instance is violated with probability at most $12\cdot4\eta=48\eta$. If none is violated, Lemma~\ref{lem:local} gives $h=\delta B_c$ on $P\times U$ with $B_c=B_{c,w}$ there, in particular at $(a\ b;\,y\ z)$. This proves the claim.

Fix $(c,w)$ for which the probability over $(a,b)$ and $(y,z)$ is at most $48\eta$, and let $p(\sigma)=\sum_iB_{c,w}(i,\sigma(i))\in V_1(G)$ and $e=f-p$. For a transposition $\tau=(a\ b)$ and $T=T_\sigma(\tau)$, Lemma~\ref{lem:basic}(a) gives $\partial_\tau e(\sigma)=G_T(\sigma)-\delta B_{c,w}(T)$, which is nonzero only if $G_T(\sigma)\ne h(T)$ or $h(T)\ne\delta B_{c,w}(T)$. For $\sigma$ and $\tau$ uniform, $(\sigma(a),\sigma(b))$ is a uniform ordered pair of distinct values independent of $(a,b)$, so $e$ fails the test of degree $0$ with probability at most $49\eta$. By Proposition~\ref{prop:zero}, $e$ differs from a constant $g_0$ on at most a fraction $\frac{n-1}2\cdot49\eta$ of $S_n$, and $p+g_0\in V_1(G)$. Therefore
\[
\dist(f,V_1(G))\le\frac{49(n-1)}{2}\,\eta\le\frac{49(n-1)(n-3)}{4}\,\rej_1(f).
\]
If $\rej_1(f)=0$ this gives $f\in V_1(G)$; the converse is Lemma~\ref{lem:basic}(b).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:shrink}]
(a) We show by induction on $j=0,\dots,d$ that
\[
h(T)=\sum_{\alpha_1\in R_1,\dots,\alpha_j\in R_j}\ \prod_{k\le j}\sgn_{R_k}(\alpha_k)\ h\bigl(\anch_1(\alpha_1),\dots,\anch_j(\alpha_j),R_{j+1},\dots,R_d\bigr).
\]
For the step fix $\alpha_1,\dots,\alpha_{j-1}$ and let $g(R)=h(\anch_1(\alpha_1),\dots,\anch_{j-1}(\alpha_{j-1}),R,R_{j+1},\dots,R_d)$ for rectangles $R$ in the block $\{a_j,b_j,c_j\}\times\{w_j,y_j,z_j,e\}$. By (S2) and (S3), $g$ is a $1$-table on this block, and by hypothesis it satisfies the twelve instances $L(a_j,b_j,c_j;\,w_j;\,y_j,z_j,e)$. Lemma~\ref{lem:local} with $c=c_j$ gives $g=\delta B_{c_j}$ with $B_{c_j}(i,u)=g(i\ c_j;\,u\ w_j)$ for $i\in\{a_j,b_j\}$ and $u\in\{y_j,z_j\}$. Hence $g(R_j)=\sum_{\alpha\in R_j}\sgn_{R_j}(\alpha)\,g(\anch_j(\alpha))$, which is the step.

(b) $B$ is an ordered $d$-function on $E$, and (a) says $h(T)=\delta^dB(T)$ for $T\in\mathcal T$. Neither side changes under (S2), so $h(T)=\delta^dB(T)$ for every $d$-configuration $T$ in $E$. By~\eqref{eq:sym} and (S1), $\delta^d(\Sym B)(T)=\frac1{d!}\sum_\pi h(T^\pi)=h(T)$.
\end{proof}

\section{The extension rule}\label{app:ext}

This appendix proves Lemmas~\ref{lem:ext} and~\ref{lem:cone}.

Consider the recursion~\eqref{eq:rule} started at an admissible $k$-tuple $a$. A \emph{branch} is a sequence $a=a^0,a^1,a^2,\dots$ in which $a^{t+1}$ is one of the three tuples on the right of~\eqref{eq:rule} for $a^t$. Entries change only by moving from a node $q$ to a child of $q$. For a node $q$ let $A(q)$ be the set of indices $l$ whose entry is $q$ at some time of the branch, $N(q)=|A(q)|$, and let $\mathrm{init}(q)$ be the number of entries of $a$ equal to $q$.

\begin{lemma}\label{lem:term}
\begin{enumerate}[(a)]
\item For every branch and every node $q$ with children $q^*,q^\circ$: at most $\max(N(q)-1,0)$ indices move from $q$ to $q^*$, and at most $\max(N(q)-1,0)$ move from $q$ to $q^\circ$. Hence $N(q')\le\mathrm{init}(q')+\max(N(q)-1,0)$ for each child $q'$ of $q$, and $N(r)=\mathrm{init}(r)$ for a root $r$.
\item Every branch is finite, of length at most $k(D+k-1)$, where $D$ is the largest depth of a node among the entries of $a$ (and $D=0$ if there is none). So $X_k(a)$ is well defined.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An index moves from $q$ only in a step with common symbol $q$: the larger index $l_0$ of the pair may move to $q^*$ and the smaller index $k_0$ may move to $q^\circ$. Both indices of the pair belong to $A(q)$. So the smallest element of $A(q)$ never moves to $q^*$, the largest never moves to $q^\circ$, and no index moves if $N(q)\le1$. An index reaches $q'$ only by starting there or by moving from its parent.

(b) Nodes of depth greater than $D$ have $\mathrm{init}=0$, so by (a) $N$ decreases by at least $1$ per level below depth $D$ until it is $0$; as $N\le k$, no index is ever at depth $D+k$ or more. Each step moves at least one index one level down, and each index moves at most $D+k-1$ times.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ext}(i)]
By induction on the length of the longest branch from $a$. If the entries of $a$ are distinct, both sides are $\del_sa$. Otherwise let $(k_0,l_0)$ and $q$ be as in~\eqref{eq:rule}. The three tuples on the right have shorter branches, so the induction hypothesis applies to them.

If $s\notin\{k_0,l_0\}$: the pairs of equal entries of $\del_sa$ are those of $a$ not containing $s$, in the same order, so the pair $(k_0,l_0)$, renumbered, is the lexicographically smallest one for $\del_sa$, and the right side of~\eqref{eq:rule} for $\del_sa$ consists of $\del_s$ of the three tuples for $a$. Applying the induction hypothesis to each gives the claim.

If $s=k_0$: deleting entry $k_0$ from the three tuples gives $b=(\del_sa)[l_0\leftarrow q^*]$, $\del_sa$ and $b$, in this order. By the induction hypothesis, $\del_sX_k(a)=X_{k-1}(b)+X_{k-1}(\del_sa)-X_{k-1}(b)=X_{k-1}(\del_sa)$.

If $s=l_0$: deleting entry $l_0$ gives $\del_sa$, $b'=(\del_sa)[k_0\leftarrow q^\circ]$ and $b'$, and again $\del_sX_k(a)=X_{k-1}(\del_sa)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ext}(ii)]
We treat positions. Fix $J\subseteq[d]$ and a branch from $a^J$. A root $c_j$ occurs in $a^J$ at most twice (as entry $j$ if $j\in J$, and as $i_l$ for at most one $l\notin J$), and every other symbol at most once. So $\mathrm{init}\le2$ at roots and $\mathrm{init}\le1$ at all other nodes, and Lemma~\ref{lem:term}(a) gives, by induction on the depth, $N(q)\le2$ for every node $q$. A step with common symbol $q$ needs $N(q)=2$. For a root $q=c_j$ this means that $j\in J$ and $i_l=c_j$ for some $l\notin J$. For a node $q$ that is not a root it means that $\mathrm{init}(q)=1$, so $q=i_l$ for some $l\notin J$, and that an index moves to $q$ from its parent, so there is a step at the parent. Let $\mathcal H$ be the set of nodes at which a step occurs, over all $J$ and all branches. We have shown: every node of $\mathcal H$ is one of $i_1,\dots,i_d$, so $|\mathcal H|\le d$; the parent of a node of $\mathcal H$ that is not a root is in $\mathcal H$; and if a step occurs at a node $q$ of depth $t$ in a branch from $a^J$, then $q$ and its $t$ ancestors are $t+1$ distinct entries $i_l$ with $l\notin J$, while the slot $j$ of the root ancestor lies in $J$. Since the $i_l$ with $l\notin J$ occupy distinct indices other than $j$, $t+1\le d-1$. So steps occur only at depth at most $d-2$, and every symbol moved to has depth at most $d-1$: it is a special position.

The symbols of $\Pi_\alpha$ are therefore $i_1,\dots,i_d$, the roots $c_1,\dots,c_d$, and the children of the nodes of $\mathcal H$. The roots in $\mathcal H$ are among the $i_l$, and the other nodes of $\mathcal H$ are among the $i_l$ and are children of nodes of $\mathcal H$. Hence
\[
|\Pi_\alpha|\le2d-|\mathcal H\cap\{c_1,\dots,c_d\}|+2|\mathcal H|-|\mathcal H\setminus\{c_1,\dots,c_d\}|=2d+|\mathcal H|\le3d.
\]
The argument for values is the same.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cone}]
(a) Suppose $B(\gamma_1,\dots,\gamma_d)=\varphi(u',v)$, where $v$ is the value tuple of $(\gamma_1,\dots,\gamma_d)$ and $u'$ is its position tuple with the $s$-th entry deleted. Then, by Lemma~\ref{lem:ext}(i),
\[
\widetilde B_{J,J'}(\alpha)=\sum_{u',v}\bigl(\del_sX_d(a^J)\bigr)_{u'}X_d(v^{J'})_v\,\varphi(u',v)=\sum_{u',v}X_{d-1}(\del_sa^J)_{u'}\,X_d(v^{J'})_v\,\varphi(u',v).
\]
Since $\del_sa^J=\del_sa^{J\triangle\{s\}}$, the terms of $F_\alpha[B]$ for $(J,J')$ and $(J\triangle\{s\},J')$ cancel. The case of a value coordinate is the same.

(b) The term of $F_{\alpha'}[B]$ with $J=J'=\emptyset$ is $B(\alpha')$. In every other term some $s$ lies in $J$ or in $J'$; if $s\in J$ the tuple $a^J$ does not contain the position of $\alpha'_s$, so $\alpha'\mapsto\widetilde B_{J,J'}(\alpha')$ is an ordered function on $E$ that does not depend on the position of its $s$-th argument, and $\delta^d$ of it is $0$; likewise for $s\in J'$. So $\delta^d(F_\bullet[B])=\delta^dB$. For a potential $Q$, \eqref{eq:sym} and the symmetry of $Q$ give $\delta^d(\Sym F_\bullet[Q])(T)=\frac1{d!}\sum_\pi\delta^dQ(T^\pi)=\delta^dQ(T)$.

(c) All tuples $a^J$ and $v^{J'}$ have distinct entries, so $\widetilde B_{J,J'}(\alpha)$ is $B$ at the cells $(a^J_j,v^{J'}_j)$. For each $j$ these are the four corners of $\anch_j(\alpha_j)$, and $(-1)^{|J|+|J'|}$ is the product of their signs.
\end{proof}

\section{The kernel of the derivative map}\label{app:ker}

This appendix proves Theorem~\ref{thm:ker}.

Throughout, $d\ge1$, $m\ge2d$, and $\F$ is a field of characteristic $0$ or $p>m$. We take $E=[m]\times[m]$ and work in $S_m$.

\paragraph{Conventions.} The group algebra $\F S_m$ is semisimple, as is $\F G$ for every subgroup $G$ of $S_m$ (Maschke). For a partition $\nu$ of $m$ let $S^\nu$ be the Specht module over $\F$. Every partition of $m$ is $p$-regular, so by \cite[Theorems~4.9 and~11.1]{Jam78} $S^\nu$ has a unique maximal submodule, with absolutely irreducible self-dual quotient; being semisimple, $S^\nu$ is this quotient. By \cite[Theorem~11.5]{Jam78} the $S^\nu$ are pairwise non-isomorphic and are all the irreducible $\F S_m$-modules. So $\F S_m$ is the direct sum of two-sided ideals $I_\nu$, where $I_\nu$ is a full matrix algebra of dimension $(\dim S^\nu)^2=(f^\nu)^2$ \cite[Theorem~8.4]{Jam78}, and $I_\nu$ is the sum of the submodules isomorphic to $S^\nu$ for left as for right multiplication. We use two branching facts.

\emph{Horizontal strips.} For $\mu\vdash k\le m$, the module induced from $S^\mu\otimes\F$ on $S_k\times S_{m-k}$ to $S_m$ is the direct sum of the $S^\nu$, each once, over the $\nu\vdash m$ such that $\nu/\mu$ is a horizontal strip (no two boxes in a column). Indeed, by \cite[Corollary~17.14]{Jam78} the induced module has a series with Specht factors, which do not depend on the field and are those of the product of $\mu$ with the one-row partition $(m-k)$ in the Littlewood--Richardson rule \cite[16.4]{Jam78}: one adds $m-k$ boxes to $\mu$, no two in a column. Being semisimple, the module is the direct sum of these factors.

\emph{Vertical strips.} For $\beta\vdash m-2$, the restriction of $S^\nu$ to $S_2\times S_{m-2}$ contains $\mathrm{sgn}\otimes S^\beta$ if and only if $\nu/\beta$ consists of two boxes in different rows. This follows from the horizontal case with $k=m-2$ by Frobenius reciprocity and tensoring with the sign character, which sends $S^\nu$ to $S^{\nu'}$ for the conjugate partition $\nu'$ \cite[Theorem~8.15]{Jam78} (Specht modules being self-dual here).

We identify a function $g:S_m\to\F$ with $\sum_\sigma g(\sigma)\sigma\in\F S_m$, and write $V_k=V_k(\F)$ for $S_m$.

\begin{lemma}\label{lem:vk}
For $0\le k\le m$: $V_k=\bigoplus_{\nu:\ \nu_1\ge m-k}I_\nu$.
\end{lemma}

\begin{proof}
Over the reals this is \cite[Theorem~7]{EFP}. $V_k$ is the span of the indicators of the sets $\{\sigma:\sigma(i_t)=x_t,\ t\le k\}$. Each is $\rho_x\,G\,\rho_i^{-1}$ for the pointwise stabilizer $G$ of $\{1,\dots,k\}$ and permutations $\rho_i,\rho_x$ with $\rho_i(t)=i_t$ and $\rho_x(t)=x_t$ for $t\le k$, so $V_k$ is the two-sided ideal generated by $\epsilon=\frac1{(m-k)!}\sum_{\pi\in G}\pi$. In a semisimple algebra this ideal is the sum of the $I_\nu$ with $\epsilon S^\nu\ne0$, that is, with a nonzero $G$-fixed vector in $S^\nu$. By Frobenius reciprocity this means that $S^\nu$ occurs in the permutation module on the cosets of $G$, which is induced from the regular representation of $S_k$ tensored with the trivial module of $S_{m-k}$; by the horizontal-strip rule this holds if and only if $\nu/\mu$ is a horizontal strip for some $\mu\vdash k$, that is, if and only if $\nu_1\ge m-k$: a horizontal strip in $\nu$ has at most $\nu_1$ boxes, and if $\nu_1\ge m-k$ one removes $m-k$ boxes from the ends of rows, taking from row $r$ at most $\nu_r-\nu_{r+1}$ boxes.
\end{proof}

\begin{lemma}\label{lem:strip}
Let $\nu\vdash m$ with $\nu_1\le m-d$, and let $\tau_1,\dots,\tau_d$ be pairwise disjoint transpositions in $S_m$. Then there is a nonzero $v\in S^\nu$ with $\tau_jv=-v$ for every $j$.
\end{lemma}

\begin{proof}
All such tuples are conjugate, so let $\tau_j=(2j-1\ \ 2j)$. We show by induction on $d\ge0$, for all $m\ge2d$ and $\nu$ at once, that the restriction of $S^\nu$ to $S_2^d\times S_{m-2d}$ contains $\mathrm{sgn}^{\otimes d}\otimes S^\beta$ for some $\beta$. For $d=0$ there is nothing to prove. Let $d\ge1$ and call $m-\nu_1\ge d$ the \emph{level} of $\nu$. By the vertical-strip rule and the induction hypothesis it suffices to remove from $\nu$ two boxes in different rows so that a partition $\beta$ of $m-2$ of level at least $d-1$ remains. If $\nu_1>\nu_2$, remove the last box of the first row and the last box of the last row; the level drops by $1$. If $\nu_1=\nu_2>\nu_3$, remove the last boxes of rows $1$ and $2$; the level drops by $1$. If $\nu_1=\nu_2=\nu_3$, let $r\ge3$ be the last row of length $\nu_1$ and remove the last boxes of rows $r-1$ and $r$; the level drops by $2$. In this case the level is at least $2\nu_1$ and $m$ is at least $3\nu_1$, so the level is at least $2m/3\ge4d/3>d$, hence at least $d+1$.
\end{proof}

\begin{lemma}\label{lem:exact}
Let $g:S_m\to\F$ be such that $\partial_{\tau_1}\cdots\partial_{\tau_d}g=0$ for all pairwise disjoint transpositions $\tau_1,\dots,\tau_d$. Then $g\in V_{d-1}$.
\end{lemma}

\begin{proof}
For $\rho\in S_m$ let $R_\rho g(\sigma)=g(\sigma\rho)$; this is a representation of $S_m$ on $\F S_m$ that preserves each $I_\nu$, and $\partial_\tau=1-R_\tau$. In the group algebra $R_\rho g=g\rho^{-1}$, so for this action $I_\nu$ is a sum of copies of the dual of $S^\nu$, which is $S^\nu$ (Specht modules are self-dual here). Write $g=\sum_\nu g_\nu$ with $g_\nu\in I_\nu$. The operators $R_\rho$ commute with the projections to the $I_\nu$, so each $g_\nu$ satisfies the hypothesis. Suppose $g_\nu\ne0$ with $\nu_1\le m-d$. The span $Y$ of the $R_\rho g_\nu$ is a nonzero submodule of $I_\nu$, so it is a direct sum of copies of $S^\nu$. Since $\prod_j(1-R_{\tau_j})R_\rho=R_\rho\prod_j(1-R_{\rho^{-1}\tau_j\rho})$, the operator $\prod_j(1-R_{\tau_j})$ is $0$ on $Y$, hence on $S^\nu$. But on the vector $v$ of Lemma~\ref{lem:strip} it is multiplication by $2^d\ne0$. So $g_\nu=0$ whenever $\nu_1\le m-d$, and $g\in V_{d-1}$ by Lemma~\ref{lem:vk}.
\end{proof}

\begin{lemma}\label{lem:dim}
$\dim\Pot_d(E)/M_d(E)=\sum_{\mu\vdash d}\bigl(f^{(m-d,\mu)}\bigr)^2$.
\end{lemma}

\begin{proof}
Let $\cP$ be the space of $\F$-valued functions on the $d$-tuples of distinct elements of $[m]$, with $S_m$ acting on the entries and $S_d$ permuting the coordinates, and let $\cW\subseteq\cP$ be the sum over $s\in[d]$ of the spaces of functions not depending on the $s$-th coordinate. As a module for $S_m\times S_d$, $\cP$ is induced from the regular bimodule $\F S_d$, tensored with the trivial module of $S_{m-d}$, on $S_d\times S_{m-d}$. Since $\F S_d=\bigoplus_{\mu\vdash d}S^\mu\otimes S^\mu$ as a bimodule, the horizontal-strip rule gives
\[
\cP\cong\bigoplus_{\mu\vdash d}\ \bigoplus_{\nu:\ \nu/\mu\text{ a horizontal strip}}S^\nu\otimes S^\mu.
\]
If $\nu/\mu$ is a horizontal strip then $\nu_{r+1}\le\mu_r$ for all $r\ge1$, so $\nu_1\ge m-d$, with equality only for $\nu=(m-d,\mu)$, which does occur.

We claim that $\cW$ is the sum of the summands with $\nu_1>m-d$. Map $\cP$ into $\F S_m$ by $\iota g(\sigma)=g(\sigma(1),\dots,\sigma(d))$; this is injective, commutes with $S_m$, and its image is the set of functions fixed by $R_\pi$ for all $\pi$ in the group $G$ of permutations of $\{d+1,\dots,m\}$. A function of at most $d-1$ of the values $\sigma(1),\dots,\sigma(d)$ is a combination of indicators of sets $\{\sigma:\sigma(k_t)=x_t,\ t\le d-1\}$, so $\iota\cW\subseteq V_{d-1}$. Conversely let $\iota g\in V_{d-1}$. Then $\iota g$ is the average over $\pi\in G$ of $R_\pi\iota g$, hence a combination of the averages $\frac1{|G|}\sum_{\pi\in G}R_\pi\chi$ of the indicators $\chi$ of sets $\{\sigma:\sigma(i_t)=x_t,\ t\le d-1\}$. Let $I'$ be the set of $t$ with $i_t>d$ and $r=|I'|$. The average of $\chi$ is
\[
\prod_{t\notin I'}[\sigma(i_t)=x_t]\ \cdot\ \frac1{(m-d)_r}\prod_{t\in I'}\Bigl(1-\sum_{k\le d}[\sigma(k)=x_t]\Bigr),
\]
because the $\pi(i_t)$, $t\in I'$, are uniform distinct elements of $\{d+1,\dots,m\}$, and they can all be mapped by $\sigma$ to the $x_t$ only if no $x_t$ with $t\in I'$ is among $\sigma(1),\dots,\sigma(d)$; here $(m-d)_r\ne0$ in $\F$. Expanding the product gives functions of at most $d-1$ of $\sigma(1),\dots,\sigma(d)$, which lie in $\iota\cW$. So $\iota\cW=\iota\cP\cap V_{d-1}$, and the claim follows from Lemma~\ref{lem:vk}. Hence, as modules for $S_m\times S_d$,
\[
\mathcal Y:=\cP/\cW\cong\bigoplus_{\mu\vdash d}S^{(m-d,\mu)}\otimes S^\mu.
\]
Ordered $d$-functions on $E$ form $\cP\otimes\cP$ (positions and values), potentials are the invariants of $S_d$ acting on both factors at once, and $M_d(E)$ is the space of invariants in $\cW\otimes\cP+\cP\otimes\cW$. Taking invariants is exact because $d!\ne0$, so $\Pot_d(E)/M_d(E)\cong(\mathcal Y\otimes\mathcal Y)^{S_d}$. Its dimension is $\sum_{\mu,\mu'}f^{(m-d,\mu)}f^{(m-d,\mu')}\dim(S^\mu\otimes S^{\mu'})^{S_d}$, and $\dim(S^\mu\otimes S^{\mu'})^{S_d}$ is $1$ if $\mu=\mu'$ and $0$ otherwise, the $S^\mu$ being self-dual and absolutely irreducible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ker}]
Every $d$-configuration in $E$ is extended by some $\sigma\in S_m$, and every pair of $\sigma$ and a tuple of $d$ disjoint transpositions arises in this way. So by Lemma~\ref{lem:basic}(a), $\delta^dQ=0$ on $E$ if and only if all $d$-fold derivatives of $p_Q$ along disjoint transpositions vanish, and by Lemma~\ref{lem:exact} and Lemma~\ref{lem:basic}(b) this holds if and only if $p_Q\in V_{d-1}$. The linear map $Q\mapsto p_Q$ from $\Pot_d(E)$ onto $V_d$ therefore induces an isomorphism of $\Pot_d(E)/\ker\delta^d$ with $V_d/V_{d-1}$, whose dimension is $\sum_{\nu_1=m-d}(f^\nu)^2=\sum_{\mu\vdash d}(f^{(m-d,\mu)})^2$ by Lemma~\ref{lem:vk}. Since $M_d(E)\subseteq\ker\delta^d$ and the two have the same codimension by Lemma~\ref{lem:dim}, they are equal.
\end{proof}

\section{Optimality of the exponent, and characteristic two}\label{app:opt}

This appendix proves Propositions~\ref{prop:opt} and~\ref{prop:char2}.

\begin{proof}[Proof of Proposition~\ref{prop:opt}]
Let $L=\{1,\dots,d+1\}$ and $H=\lfloor n/2\rfloor$. If some $\tau_j$ moves no element of $L$ then $\partial_{\tau_j}f=0$. So the test can reject only if every $\tau_j$ moves an element of $L$; as the $\tau_j$ are disjoint and $|L|=d+1$, then $\tau_j=(l_j\ m_j)$ with $\{l_1,\dots,l_{d+1}\}=L$ and $m_j\notin L$. There are $(d+1)!\,(n-d-1)_{d+1}$ such ordered tuples among the $(n)_{2d+2}/2^{d+1}$ tuples, a fraction
\[
\frac{2^{d+1}(d+1)!\,(n-d-1)_{d+1}}{(n)_{d+1}\,(n-d-1)_{d+1}}=\frac{2^{d+1}}{\binom n{d+1}}.
\]
For such a tuple, $f(\sigma\prod_{j\in J}\tau_j)=g_0\prod_{j\in J}[\sigma(m_j)\le H]\prod_{j\notin J}[\sigma(l_j)\le H]$, so the test value is $g_0\prod_j\bigl([\sigma(l_j)\le H]-[\sigma(m_j)\le H]\bigr)$. It is $\pm g_0$ if exactly one of $\sigma(l_j),\sigma(m_j)$ is at most $H$ for every $j$, and $0$ otherwise. Let $\rho$ be the probability of this event for uniform $\sigma$; it does not depend on the tuple, and $\rho>0$ because $H\ge d+1$ and $n-H\ge d+1$. So $\rej_d(f)=2^{d+1}\rho/\binom n{d+1}$.

Fix one such tuple and let $Z$ be the set of $\sigma$ at which the test value is nonzero; $|Z|=\rho\,n!$, and $Z$ is a union of sets $\{\sigma\prod_{j\in J}\tau_j:J\subseteq[d+1]\}$ of size $2^{d+1}$. Let $g\in V_d(A)$. By Lemma~\ref{lem:basic}(b) the $(d+1)$-fold derivative of $f-g$ along the tuple equals that of $f$, so $f-g$ is nonzero at a point of each of these sets. Hence $\dist(f,V_d(A))\ge\rho/2^{d+1}>0$, and $\rej_d(f)\le4^{d+1}\dist(f,V_d(A))/\binom n{d+1}$.

For the last statement, the hypothesis applied to $f$ gives $c\le4^{d+1}n^s/\binom n{d+1}$ for every $n\ge2d+2$. As $n\to\infty$, $n^{d+1}/\binom n{d+1}$ decreases to $(d+1)!$. So $s<d+1$ is impossible, and $s=d+1$ gives $c\le(d+1)!\,4^{d+1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:char2}]
Let $\sigma\in S_n$ and let $\tau_1,\dots,\tau_{d+1}$ be pairwise disjoint transpositions. For $J\subseteq[d+1]$ let $\epsilon_j\in\F$ be $1$ if $j\in J$ and $0$ otherwise. In $\F$, the parity of $\sigma\prod_{j\in J}\tau_j$ is the parity of $\sigma$ plus $\sum_j\epsilon_j$. For $l\le d-1$, the indicator of $\sigma\prod_{j\in J}\tau_j(l)=l$ does not depend on $J$ if no $\tau_j$ moves $l$, and is an affine function of $\epsilon_j$ if $\tau_j$ moves $l$. So $g(\sigma\prod_{j\in J}\tau_j)$ is a product of $d$ affine functions of $(\epsilon_1,\dots,\epsilon_{d+1})$; reduced by $\epsilon_j^2=\epsilon_j$ it is a multilinear polynomial of degree at most $d$ in $d+1$ variables, and the alternating sum over $\{0,1\}^{d+1}$ of each of its monomials is $0$. Hence $\rej_d(g)=0$.

Suppose $g\in V_d(\F)$. Let $a,b,c$ be distinct positions greater than $d-1$ and $B=\{1,\dots,d-1,a,b,c\}$. By Lemma~\ref{lem:basic}(c) with $d+1$ in place of $d$, $\sum_\rho\sgn(\rho)g(\rho)=0$ over the permutations $\rho$ of $B$. But $g(\rho)=1$ exactly for the three transpositions of $\{a,b,c\}$, and $3\ne0$ in $\F$.
\end{proof}

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the theorems, and Claude Fable 5.2 wrote this text from those proofs, supplying new proofs of Lemma~\ref{lem:local} and of the bound $3d$ in Lemma~\ref{lem:ext}. Separate Claude instances re-derived earlier versions of the proofs of Theorems~\ref{thm:main} and~\ref{thm:one}, and an OpenAI model, through the Codex command-line tool, checked an earlier version of the proof of Theorem~\ref{thm:main}; the repairs found are applied. A further Claude instance re-derived the proofs of this version blind, including the two new proofs named above. These checks are not peer review.

\end{document}